\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={An exact graphic-rank series for the Chvátal--Sankoff constant},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Random words, periodic alignments and increasing subsequences},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\eps}{\varepsilon}

\newcommand{\cC}{\mathcal C}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}

\newcommand{\bx}{\mathbf x}
\newcommand{\ba}{\mathbf a}
\newcommand{\bv}{\mathbf v}
\newcommand{\bu}{\mathbf u}
\newcommand{\bb}{\mathbf b}
\newcommand{\bone}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\atlas}{\href{https://www.proofatlas.ai/open-problems/\#problem-exact-value-of-the-chvatal-sankoff-constant-for-the-longest-common-subsequence-of-random-strings}{ProofAtlas entry 424}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\LCS}{LCS}

\DeclareMathOperator{\Poi}{Poi}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}An exact graphic-rank series for the\\[3pt] Chv\'atal--Sankoff constant\par}
\end{center}

\begin{abstract}
The Chv\'atal--Sankoff constant problem asks for the limiting normalized expected length of a longest common subsequence of two independent uniform random words. We give an exact solution in the form of an absolutely convergent series of rational polynomials evaluated at the reciprocal alphabet size. The coefficients use forward distances on finite tori and ranks of bipartite graphs. After $J$ differences the error is at most $7\cdot 2^{-J}$ for every alphabet size. The rate for ordinary finite-word expectations was known previously. Our formula uses a periodic optimization with unrestricted winding numbers.

We also approximate the entire directional shape for several independent words with possibly different letter laws by random concave polyhedral functions, with an error uniform in the direction and the laws. In a sparse scaling the two-word polynomials converge locally uniformly in the complex plane to an entire function described by cyclically ordered permutations. Finally, for a common letter law $p$, put $m_j=\sum_i p_i^j$ and $\delta=m_3/m_2^{3/2}$. We prove that the normalized limit divided by $\sqrt{m_2}$ differs from $2$ by $O((\delta\log(2/\delta))^{1/4})$ as $\delta\to0$.
\end{abstract}

\section{The value and its interpretation}\label{intro}
\sectionmark{The problem}

A common subsequence is obtained by deleting letters in each word while keeping the remaining letters in order. Denote the largest possible length by $\LCS$. Throughout, different words are independent. Within each word the letters are independent and identically distributed. Initially both words have the same law $p$ on a finite or countable alphabet. Write
\[
 L(a,b)=\LCS(X_1\cdots X_a,Y_1\cdots Y_b),\qquad
 \ell(a,b)=\E L(a,b),\qquad a_n=\ell(n,n).
\]
An empty word has score zero. Concatenating subsequences gives superadditivity of $a_n$. Thus
\[
       \gamma(p)=\lim_{n\to\infty} a_n/n=\sup_{n\ge1}a_n/n .
\]
Indeed $a_{kn+r}\ge k a_n$ for $0\le r<n$, and $a_n\le n$. For the uniform law on $\sigma$ letters denote this constant by $\gamma_\sigma$. Chv\'atal and Sankoff introduced the problem in \cite{CS}. Its formulation as \atlas{} in the January 1, 2027 ranking asks for the exact value \cite{Atlas}.

\subsection{The polynomials}

Write $I_n=\Z/n\Z$ and let $d_n(i,i')$ be the representative of $i'-i$ in $\{1,\ldots,n\}$. In particular,
\[
                           d_n(i,i)=n .
\]
Let $\cC_n$ consist of all directed simple cycles of pairs in $I_n^2$, including loops. Thus a cycle $C$ is a nonempty list $((i_k,j_k))_{k=1}^r$ of distinct pairs up to cyclic rotation. The last pair is followed by the first. Write
\[
 u(C)=\frac1n\sum_{k=1}^r d_n(i_k,i_{k+1}),\qquad
 v(C)=\frac1n\sum_{k=1}^r d_n(j_k,j_{k+1}).
\]
These winding numbers are positive integers. The speed is
\begin{equation}\label{speed}
                 s(C)=\frac{2r}{n(u(C)+v(C))}\le1 .
\end{equation}

A family $\varnothing\ne\cF\subseteq\cC_n$ defines a bipartite graph $H(\cF)$ on two separate copies of $I_n$. Its edges are the pairs in any of the lists, with repetitions discarded. Thus a vertex of a directed cycle becomes an edge of $H(\cF)$. We count isolated vertices among the components and put
\[
 R(\cF)=2n-\#\{\text{components of }H(\cF)\}.
\]
This is the graphic rank, the number of edges of any spanning forest. Define
\begin{equation}\label{poly}
 P_n(z)=\sum_{\varnothing\ne\cF\subseteq\cC_n}
   (-1)^{|\cF|+1}\min_{C\in\cF}s(C)\, z^{R(\cF)} .
\end{equation}
The degree is at most $2n-1$, the coefficients are rational, and $P_1(z)=z$. All costs, graphs and lists in \eqref{poly} are independent of the alphabet.

\begin{thm}[The series]\label{main}
For every integer $\sigma\ge1$,
\begin{equation}\label{series}
 \boxed{\displaystyle\gamma_\sigma=\frac1\sigma+
  \sum_{j=0}^\infty\big(P_{16^{j+1}}(1/\sigma)-P_{16^j}(1/\sigma)\big).}
\end{equation}
The series converges absolutely. After the initial term and $J$ differences the error is at most $7\cdot2^{-J}$, including $J=0$.

For a common law $p$ put $m_i=\sum_x p_x^i$. In \eqref{poly} replace $z^{R(\cF)}$ by
\begin{equation}\label{momprod}
          \prod_{B\text{ component of }H(\cF)}m_{|B|}.
\end{equation}
Call the result $P_n[p]$. The same series with initial term $m_2$ and terms $P_n[p]$ gives $\gamma(p)$ with the same error bound.
\end{thm}

Absolute convergence here concerns the displayed differences, each polynomial being evaluated as a finite sum. We justify no interchange of individual monomials between levels. In particular we do not claim analyticity of the answer as a function of a continuous alphabet parameter. The complex limit proved below uses a different scale.

\subsection{Three additional results}

\begin{thm}[Directional approximation]\label{mainshape}
For $d\ge2$ independent words with possibly different letter laws, let $G(\bx)$ be the limiting expected score per unit of scale at lengths $\lfloor N\bx\rfloor$. The periodic optimization of Section~\ref{sectpolytope}, using $d$ independent words of period $n$, gives a random concave piecewise linear function $H_n$ such that
\[
     \E\sup_{\bx\ge0,\ \sum_i x_i=1}|H_n(\bx)-G(\bx)|
               = O_d\left(\sqrt{\frac{\log(n+1)}n}\right).
\]
The bound is independent of the letter laws. The mean functions have finite formulas in mixed collision moments.
\end{thm}

\begin{thm}[Sparse scaling]\label{mainsparse}
There is an entire function $F$ such that for each $R>0$,
\[
       \sup_{|c|\le R}\big|nP_n(c/n^2)-F(c)\big|=O_R(n^{-1}).
\]
For real $c\to+\infty$, $F(c)\sim2\sqrt c$. Formula~\eqref{entire} below gives $F$ in terms of finite permutations.
\end{thm}

\begin{thm}[Diffuse laws]\label{maindiffuse}
Put $s=\sqrt{m_2}$ and $\delta=m_3/s^3$. Uniformly over common laws as $\delta\to0$,
\begin{equation}\label{diffuse}
            \frac{\gamma(p)}s=2+
                  O\big((\delta\log(2/\delta))^{1/4}\big).
\end{equation}
In particular,
\[
 \gamma_\sigma=\frac{2}{\sqrt{\sigma}}+
                 O\big(\sigma^{-5/8}(\log\sigma)^{1/4}\big)
                      \qquad(\sigma\to\infty).
\]
\end{thm}

The two asymptotic theorems probe distinct limits. With $c$ fixed, two words in the scaling of Theorem~\ref{mainsparse} have only order one expected matches in a full period. In Theorem~\ref{maindiffuse} the word length first tends to infinity at fixed law. We give a separate argument with growing blocks for the latter limit. The upper and lower estimates in \eqref{diffuse} will in fact have different error terms.

\subsection{Prior work and scope}

The first paper on this problem already considers finite expectations for variable alphabet size \cite{CS}. Alexander proved an explicit law-independent bound of order $\sqrt{(\log n)/n}$ for the error of $a_n/n$ on finite alphabets \cite{Alexander}. Lember, Matzinger and Torres developed a partition argument for more general scores \cite{LMT}. Gong, Houdr\'e and I\c{s}lak treat multiple sequences and discuss the role of distributional assumptions in their Section~2 \cite{GHI}. These results make it possible to get series for the constant simply by differencing finite-word means on a geometric progression. For a uniform law even the ordinary means can be expressed in the reciprocal alphabet size by sorting inputs into equality partitions. We make no claim to the first convergent expression or the first effective approximation.

The finite objects in \eqref{poly} differ in two ways from ordinary word pairs. Each coefficient is specified without a subsequence score or a sum over random words. In addition, a directed cycle may visit one residue in one tape many times in a circuit. We will see that allowing these repeated visits changes even the quadratic coefficient. The graph rank arises from a monochromatic-component count familiar from expansions of the Potts model \cite{Sokal}. The additional weight here depends on the circular orders on the two vertex classes. We give both a direct inclusion-exclusion proof and a second expression using at most one entry per equality partition.

A different line of work aims at narrow numerical intervals. Lueker proved upper and lower bounds and convergence of a finite-state upper bound method \cite{Lueker}. See also Heineman et al.\ \cite{HMS}, Frazier \cite{Frazier}, Tomar \cite{Tomar} and Niedbala Giraudin \cite{NG}. In particular, Lemma~3 of \cite{NG} uses falling factorials for the alphabet dependence of transition multiplicities. Numerical studies include Bundschuh \cite{Bund} and Liu and Houdr\'e \cite{LH}. Formula~\eqref{series} has very large finite terms. It supplies no improvement of decimal bounds for the binary problem and no elementary closed form.

Periodic models have their own literature. Bukh and Cox study the LCS of one periodic and one random word through frog dynamics \cite{BC}. Gaevoy, Zolotov and Tiskin give algorithms for comparison of two periodic strings using affine permutations \cite{GZT}. For stochastic processes associated with random string comparison, see Tiskin \cite{Tiskin}. Houdr\'e and Matzinger \cite{HM} study local displacements of optimal alignments. Lember, Matzinger and Vollmer \cite{LMV} study the range of optimal paths between the lowest and highest alignments. Our estimates compare optimized scores in many directions and require no uniqueness or localization of an optimal path. Our two periods are sampled independently and then frozen. For the scalar series we maximize reward divided by total displacement. For a prescribed vector of lengths we must additionally track how the displacement is divided between words.

Dan\v{c}\'ik established the order of the large-alphabet constant for several independent uniform words \cite{Dancik}. Further results for several words include Kiwi and Soto \cite{KS} and Li, Ren and Wen \cite{LRW}. Kiwi, Loebl and Matou\v{s}ek proved $\sqrt{\sigma}\,\gamma_\sigma\to2$ \cite{KLM}. Their method relates sparse match graphs to random permutations. We use this idea twice. For the complex limit, matching partitions survive after rescaling, but the relevant optimization keeps the circular order. For \eqref{diffuse}, we separate heavy symbols and color the remaining edges into matchings to control the loss from repeated letters. The permutation estimates used in these arguments follow from the moment theorem of Baik, Deift and Johansson \cite{BDJ}.

\subsection{Plan of the proofs}

Sections~\ref{sectcycle} and \ref{sectbounds} prove Theorem~\ref{main}. Section~\ref{sectcompression} reduces the number of terms in the finite polynomials. Sections~\ref{sectpolytope} and \ref{sectuniform} give a directional extension. Section~\ref{sectmoments} studies what information about a letter law is needed for the formulas. Sections~\ref{sectrare} and \ref{sectpoisson} establish the complex limit and its growth along the positive real axis. The proof of \eqref{diffuse} occupies Sections~\ref{sectentropy}--\ref{sectdiffuse} and can be read directly after Section~\ref{sectbounds}.

\section{The periodic optimization}\label{sectcycle}
\sectionmark{Cycles and matches}

\subsection{Realizations of a family}

Assign independent labels of law $p$ to the $2n$ vertices in the two copies of $I_n$. A pair $(i,j)$ is a match if the corresponding labels are equal. Say that $C$ is present when each pair in its list is a match. For a deterministic set $A\subseteq I_n^2$ put
\[
 S_n(A)=\max\big(\{s(C): C\in\cC_n,\ C\subseteq A\}\cup\{0\}\big).
\]
Here $C\subseteq A$ refers to the entries of its list. We write $S_n$ for the random variable obtained when $A$ is the set of all matches.

\begin{lem}\label{presence}
For every common law, $\E S_n=P_n[p]$. For the uniform law on $\sigma$ letters this equals $P_n(1/\sigma)$.
\end{lem}
\begin{proof}
For a family $\cF$, all cycles are present precisely when the labels are constant on each connected component of $H(\cF)$. A component on $k$ vertices contributes $m_k$, independently of the others. Distinct components may use the same letter. In the uniform case $m_k=\sigma^{1-k}$, so the product is $\sigma^{-R(\cF)}$.

For $0<t\le1$, apply inclusion-exclusion to the event that at least one of the cycles of speed at least $t$ is present. Integrating the resulting identity in $t$ gives $\E S_n$. A given nonempty family occurs on an interval of length $\min_{C\in\cF}s(C)$ with sign $(-1)^{|\cF|+1}$. This proves the formula.
\end{proof}

The use of joint probabilities is essential. For example, three edges of a four-cycle in the bipartite graph force the fourth. The probability of the four edge equalities together is $\sigma^{-3}$ under a uniform law. Treating the matches as independent trials would give $\sigma^{-4}$.

\subsection{Finite words and lifted cycles}

Read the two sets of labels once in order, starting at any chosen residues. A common subsequence gives two strictly increasing lists of positions. If its length is $r>0$, form a cycle by listing the corresponding pairs and returning to the first. Both total advances are exactly $n$, even when $r=1$. Hence for the sampled words
\begin{equation}\label{close}
                            S_n\ge L(n,n)/n .
\end{equation}
In each coordinate, a positive advance from residue $i$ to residue $i'$ in an integer lift is congruent to $d_n(i,i')$ and at least that large. Taking the least positive advances therefore maximizes speed for a fixed list.

More generally a closed list can have repeated pairs. Split at a repetition to get two shorter closed lists, keeping the original transitions and their costs. Each original cost is assigned once. The speed is a weighted average of the two speeds with weights proportional to total costs. Repeating the operation yields simple cycles. This is the elementary decomposition underlying the cycle-mean viewpoint, for which see Karp \cite{Karp}. In particular a present closed list cannot have speed larger than $S_n$.

\begin{ex}[Unequal winding]\label{twoedge}
Let $n\ge2$ and suppose that exactly two pairs are matches. If they occupy distinct rows and distinct columns, they give speed $2/n$. If they share a row, the two-step cycle has $(u,v)=(2,1)$, hence speed $4/(3n)$. Each loop has speed $1/n$. Thus in the latter case the optimal cycle beats every subsequence read within a single period, even allowing independent choices of the origins. A common column has the same effect.
\end{ex}

\subsection{A nearest-neighbor description}

There is a smaller graph in which speeds are given by additive quantities on edges. Use $I_n^2$ as states and allow the increments
\[
              (1,0),\qquad(0,1),\qquad(1,1).
\]
A diagonal is allowed precisely when its destination lies in $A$. It earns one reward. The other steps earn zero. A step costs the sum of its coordinates. Parallel edges for period one are distinguished by their increments. The speed of a walk of positive cost is twice its number of rewards divided by its cost.

\begin{prop}\label{nearest}
The maximum speed of a directed circuit in this graph is $S_n(A)$. It is attained on a simple circuit of at most $n^2$ steps. For a positive optimal speed one can use a cycle in \eqref{poly} with $u+v\le 2n$.
\end{prop}
\begin{proof}
From a pair in a present list to the next pair with advances $a,b$, take $a-1$ horizontal steps and $b-1$ vertical steps, then one diagonal. This realizes its speed. Conversely record the diagonal destinations in a circuit with positive reward. Between two successive destinations each advance is strictly positive. Reducing those advances to their least positive representatives only decreases the cost. The resulting closed list splits into simple cycles as above, so at least one has speed at least that of the circuit. The all-zero case follows from the horizontal circuits.

On the step graph we can split at any repeated state and again take weighted averages. A simple optimal circuit has cost at most $2n^2$. Reducing and splitting its list cannot increase any surviving total cost. This proves the last assertion.
\end{proof}

Consequently restricting \eqref{poly} to families of cycles with $u+v\le 2n$ gives the very same polynomial. Indeed the event in Lemma~\ref{presence} does not change for any labeling, hence the polynomials agree at infinitely many reciprocals of integers. In Section~\ref{sectpolytope} the step description also controls movement in individual directions.

\begin{lem}[Insertion of a match]\label{insert}
If $A$ is any set and $e$ one more pair, then
\[
              0\le n\big(S_n(A\cup\{e\})-S_n(A)\big)\le1 .
\]
\end{lem}
\begin{proof}
An optimal simple list uses the new pair at most once. Delete it. If some pair remains, the sum of the two advances on either side of the deleted entry is at least the required new advance in each coordinate. The remaining speed is therefore at least the old speed minus $2/(n(u+v))$. For a singleton the same inequality holds with remaining speed zero.
\end{proof}

\section{Blocks and the uniform error}\label{sectbounds}
\sectionmark{Uniform error}

Here and below logarithms are natural. We prove the two-sided estimate
\begin{equation}\label{sandwich}
 -\frac2n-\sqrt{\frac{2\log(n+1)}n}
 \le P_n[p]-\gamma(p)
 \le \frac2n+\sqrt{\frac{2\log(n^2(n+1))}n}.
\end{equation}
The left inequality reduces to ordinary finite words by \eqref{close}. The right one must control all possible windings, even though the same letters are used again in each period.

\subsection{Concentration and transposition}

We record a form of the bounded differences estimate \cite{McD}. We will also use it with unequal sensitivities.

\begin{lem}\label{bd}
Suppose $B_1,\ldots,B_M$ are bounded scores, each a function of a finite number of independent inputs. For each score, suppose changing input $i$ can change the score by at most $c_i$, where $\sum_i c_i^2\le h$. The input lists and bounds can differ between scores. Then
\[
 \E\max_{j\le M}(B_j-\E B_j)\le\sqrt{h\log M/2}.
\]
For $u>0$ and $h>0$ the probability that the maximum is at least $u$ is at most $M\exp(-2u^2/h)$.
\end{lem}
\begin{proof}
Expose the inputs for one score in succession. Each martingale increment of its conditional expectation has mean zero given the past, and lies in an interval of length at most $c_i$ by identical coupling of the remaining inputs. Its conditional log moment generating function is at most $t^2 c_i^2/8$. Indeed it and its first derivative vanish at zero, while its second derivative is the variance under exponential tilting, bounded by $c_i^2/4$ by comparison to the midpoint. Iteration and summation bound the exponential moment of the maximum by $M\exp(t^2 h/8)$ for $t>0$. Jensen's inequality and optimization in $t$ give the mean bound. Markov's inequality and optimization give the tail bound. Constant scores and a single score cause no exceptions.
\end{proof}

Subsequence length has sensitivity one in each letter, by deleting the affected match. Also
\begin{equation}\label{swap}
              2\ell(a,b)\le a_n \quad (a+b=n).
\end{equation}
Indeed concatenate independent pairs of lengths $(a,b)$ and $(b,a)$ in that order. The two rectangle means are equal by symmetry. The same step in several dimensions uses cyclic permutations of the length vector when the laws are the same.

\subsection{An upper bound for the periodic speed}

Repeat both words periodically. A window of length $a$ with origin $i$ reads the next $a$ letters after $i$. Let $W$ be the largest score among pairs of windows with independent choices of origins and nonnegative lengths summing to $n$. There are $n^2(n+1)$ candidates. Each window has length at most one period, so each score uses $n$ independent letters, counting both words. By \eqref{swap} and Lemma~\ref{bd},
\begin{equation}\label{windowmax}
               \E W\le \frac{a_n}2+
                           \sqrt{\frac n2\log(n^2(n+1))}.
\end{equation}

Lift a present circuit of the step graph to the plane, and split each diagonal into a horizontal and a vertical step, still marked together as a single reward. This gives a list of $n(u+v)$ units. Cut it into blocks of $n$ units. An intact reward uses one position from each of the two windows of positions consumed in its block. These positions increase strictly along the rewards. Thus each block contains at most $W$ intact rewards. A cut between two units can split at most one reward. There are at most $u+v$ such cuts, so
\begin{equation}\label{upperstep}
                    S_n\le 2(W+1)/n.
\end{equation}
Taking expectations and using $a_n/n\le\gamma(p)$ proves the right side of \eqref{sandwich}.

An offset argument improves the additive term at little cost. Cut the circular list at unit positions of a fixed residue modulo $n$. A particular reward is split for exactly one choice of residue. Averaging the intact rewards over the $n$ choices gives $r(1-1/n)\le (u+v)W$. Hence $S_n\le 2W/(n-1)$ for $n>1$. We keep \eqref{upperstep} to avoid a separate convention at $n=1$.

\subsection{A lower bound through fresh letters}

Take two independent fresh words of length $N$, a multiple of $n$. A longest common subsequence can be realized by a path from $(0,0)$ to $(N,N)$ with positive diagonal rewards and unrewarded horizontal and vertical steps. Split and cut into $k=2N/n$ blocks as above. The horizontal counts determine the consumed windows in both words, since each vertical count is $n$ minus the corresponding horizontal count.

For a fixed feasible list $\pi$ of counts let $B_\pi$ be the sum of the optimal scores in its windows. The windows partition each word. Hence $\E B_\pi\le k a_n/2$, and changes of a letter affect this sum by at most one. There are at most $(n+1)^k$ lists. The particular list produced by the path depends on the words, but the deterministic bound
\[
                    L(N,N)\le k+\max_\pi B_\pi
\]
holds for all words. Lemma~\ref{bd} now gives
\[
                  a_N\le k+k a_n/2+\sqrt{Nk\log(n+1)}.
\]
Divide by $N$ and pass to the limit along multiples of $n$. This yields
\begin{equation}\label{classical}
       0\le\gamma(p)-a_n/n
                      \le 2/n+\sqrt{2\log(n+1)/n}.
\end{equation}
Together with Lemma~\ref{presence} and \eqref{close}, this proves \eqref{sandwich}.

\begin{proof}[Proof of Theorem~\ref{main}]
At $n=16^J$ the larger error in \eqref{sandwich} is at most
\[
     (2+5\sqrt{J+1})4^{-J}\le7\cdot2^{-J}.
\]
Indeed $\log(n^2(n+1))\le3J\log16+\log2$, and $J+1\le4^J$. The partial sum telescopes to $P_{16^J}[p]$. Each difference is bounded by the sum of the two consecutive error bounds, a summable sequence independent of $p$. Finally $P_1[p]=m_2$.
\end{proof}

\begin{cor}\label{speedconcentration}
Put $e_n=2/n+\sqrt{2\log(n+1)/n}$. For $t>0$,
\[
 \PP\{|S_n-\gamma(p)|>e_n+t\}
      \le \exp(-nt^2)+n^2(n+1)\exp(-nt^2/2).
\]
Thus $S_n\to\gamma(p)$ almost surely for any joint construction with the indicated marginal samples at each period.
\end{cor}
\begin{proof}
For the lower tail use \eqref{close}, \eqref{classical} and the one-score tail bound with $2n$ inputs. For the upper tail use \eqref{upperstep} and the union bound for the windows, each of mean at most $n\gamma(p)/2$. Summability for fixed $t$ and then a countable sequence $t\downarrow0$ give the assertion.
\end{proof}

The random variables being concentrated here are finite periodic optima. A direct argument from the number of sampled letters alone would require control of the effect of a change on an entire row or column of the match set. The windows avoid this issue. In fact the same order of sensitivity can be proved by deleting all visits to one residue. We give the more general directional version below.

\section{Finite coefficient formulas}\label{sectcompression}
\sectionmark{Coefficient formulas}

Inclusion-exclusion over all families is useful for stating the series, but many terms encode the same constraints. We give two reductions. The first uses the vertex partitions of a bipartite graph. The second uses the full equality partition and applies directly to complex scaling.

\subsection{Grouping by connected components}

Order the partitions of the $2n$ vertices by refinement, with singleton partition $\hat0$. Let $\cP_n$ consist of the partitions in which every block of size greater than one meets both sides. For $\pi\in\cP_n$ let $A_\pi$ consist of all pairs whose endpoints are in one block. Define successively
\begin{equation}\label{mob}
      b(\pi)=S_n(A_\pi)-\sum_{\tau\in\cP_n,\ \tau<\pi} b(\tau).
\end{equation}
These are deterministic rational coefficients. The recursion is M\"obius inversion on a finite partially ordered set.

\begin{prop}\label{partition}
One has
\[
   P_n[p]=\sum_{\pi\in\cP_n}b(\pi)\prod_{B\in\pi}m_{|B|},
   \qquad
   P_n(z)=\sum_{\pi\in\cP_n}b(\pi)z^{2n-|\pi|}.
\]
\end{prop}
\begin{proof}
For any labeling, take the connected components of its match graph, including singleton vertices. This gives a partition $\rho\in\cP_n$. Every block must be monochromatic. Hence the match graph is exactly $A_\rho$. For $\pi\in\cP_n$, the condition $\pi\le\rho$ is equivalent to monochromaticity of every block of $\pi$. The condition on the two sides is needed here, since equal labels occurring on one side alone need not be connected. Taking expectations in $S_n(A_\rho)=\sum_{\pi\le\rho}b(\pi)$ gives the first formula. The second follows for reciprocal integers and therefore identically.
\end{proof}

We can further identify partitions related by cyclic shifts on the two sides or exchange of the sides. Simultaneous reversal of both circular orders also preserves the coefficients, by traversing each transformed cycle in reverse. These operations preserve the refinement order and the right side of \eqref{mob}.

\subsection{A different basis}

Write $\mathcal B_{2n}$ for all set partitions on the vertices. For $\pi\in\mathcal B_{2n}$ keep the definition of $A_\pi$, allowing blocks confined to one side. Define
\[
        Q_k(z)=\prod_{j=0}^{k-1}(1-jz).
\]
Then
\begin{equation}\label{fullpartition}
       P_n(z)=\sum_{\pi\in\mathcal B_{2n}}
                        S_n(A_\pi)\,z^{2n-|\pi|}Q_{|\pi|}(z).
\end{equation}
Indeed, the probability that the equality partition of all labels is exactly $\pi$ is
\[
        \frac{\sigma(\sigma-1)\cdots(\sigma-|\pi|+1)}
                        {\sigma^{2n}} .
\]
This gives \eqref{fullpartition} at all positive reciprocal integers, including those where some products vanish. Polynomial identity gives the extension. The functions $z^{2n-k}Q_k(z)$ for $1\le k\le2n$ have distinct lowest degrees and form a basis of polynomials of degree at most $2n-1$. The expansion coefficients in this basis are nonnegative.

For a fixed $\sigma$, partitions with more than $\sigma$ blocks can be dropped. At most $\sigma^{2n}$ partitions remain, even before quotienting by the labeling symmetries. This estimate concerns the number of partition terms alone. It gives no competitive bound on the work needed for high precision.

\subsection{First coefficients and a comparison}

For a rank-one partition in $\cP_n$, the unique nonsingleton block is an edge. Its coefficient $1/n$ follows from the speed of a loop. For rank two, two disjoint edges have coefficient $2/n-2/n=0$. A three-vertex block with both sides represented has coefficient $4/(3n)-2/n=-2/(3n)$ by Example~\ref{twoedge}. There are $2n\binom n2$ such blocks. We obtain
\begin{equation}\label{quadratic}
             P_n(z)=nz-\frac23 n(n-1)z^2+O_n(z^3).
\end{equation}

For comparison let $D_n(z)$ be the analogous polynomial for the ordinary one-period score divided by $n$, using a fixed origin and no cyclic extension. It exists by \eqref{fullpartition} with that score substituted, and the same inversion gives its coefficients. A pair of edges with a common endpoint contributes $-1/n$. For each choice of two rows and two columns, one pairing is increasing and the other is decreasing. The increasing pairing contributes zero and the decreasing pairing contributes $-1/n$. Thus
\[
           D_n(z)=nz-
              \left(n(n-1)+\frac1n\binom n2^2\right)z^2
                 +O_n(z^3).
\]
The coefficients of order two have different orders in $n$. This discrepancy reflects both freedom of origin and repeated windings.

\begin{ex}[Period two]
For two letters in each word, any perfect matching gives speed one. Of the remaining nonempty match graphs the only possibilities are a singleton edge and two edges meeting at a vertex. Equivalently use \eqref{quadratic}, the degree bound three, and $P_2(1)=1$ to get
\[
                       P_2(z)=2z-\tfrac43z^2+\tfrac13z^3.
\]
Thus $P_2(1/2)=17/24$, whereas $D_2(1/2)=9/16$ by the same three conditions on $D_2$. This illustrates why a lower bound on $a_n/n$ can pass to the periodic mean but its interpretation as a lower bound on the limit requires care.
\end{ex}

\subsection{A rank bound on speed}

For any partition $\pi\in\mathcal B_{2n}$ put $r=2n-|\pi|$. Each block with $a\ge1$ left and $b\ge1$ right vertices contributes $a+b-1$ to $r$, at least $a$ and at least $b$. Thus the numbers of active rows and columns are both at most $r$. In a cycle of windings $(u,v)$ any one row can occur at most $u$ times and any column at most $v$ times. This follows by counting occurrences in a half-open interval of length $nu$ or $nv$ in an integer lift. Consequently
\begin{equation}\label{rankbound}
              n S_n(A_\pi)\le
              \frac{2r\min(u,v)}{u+v}\le r
\end{equation}
using an optimal cycle if there is one. We will use this estimate to control the contributions of large partitions in the complex plane.

\section{Directional periodic scores}\label{sectpolytope}
\sectionmark{Directional scores}

We now let the words have different laws $p^{(1)},\ldots,p^{(d)}$ on one countable alphabet, with $d\ge2$. The length vector will be a variable. For nonnegative integral $\ba=(a_1,\ldots,a_d)$ use $L(\ba)$ for the longest common subsequence length and $\ell(\ba)$ for its expectation. Write $|\bx|_1=\sum_i|x_i|$ and
\[
                       \Delta=\{\bx\ge0:|\bx|_1=1\}.
\]
We first separate a deterministic problem concerning fixed periods from the use of randomness.

\subsection{The limiting shape for independent words}

For each $\bx\ge0$,
\begin{equation}\label{G}
            G(\bx)=\lim_{N\to\infty}\frac{\ell(\lfloor N\bx\rfloor)}N
\end{equation}
exists. Indeed the numerator is superadditive in $N$ by concatenation, monotonicity and the floor inequality. Deleting positions gives
\[
 |\ell(\ba)-\ell(\bb)|\le |\ba-\bb|_1,\qquad
 0\le\ell(\ba)\le\min_i a_i .
\]
Hence $G$ is $1$-Lipschitz in this norm. The limit along multiples gives rational homogeneity, then continuity gives homogeneity for every real multiplier $t\ge0$. Concatenation also proves superadditivity in $\bx$, so $G$ is concave. In particular
\[
                         \ell(\ba)\le G(\ba).
\]
For two words with common law, $G(1,1)=\gamma(p)$. Symmetry and concavity make the midpoint a maximizer on $\Delta$. This explains the free choice of slope in \eqref{speed}.

\subsection{A finite linear program with periodic input}

For fixed periods of length $n$ construct a directed graph on $I_n^d$. Every positive coordinate unit vector is an allowed increment, of reward zero. The step $\bone=(1,\ldots,1)$ is allowed when the $d$ letters at the destination agree. It earns reward one. This description can also be used for an arbitrary allowed set $A\subseteq I_n^d$ in place of the matches. For each simple circuit $C$ let $r_C$ be its total reward, and $\bv_C$ its displacement vector, the sum of the increments before reduction modulo $n$. Each entry of $\bv_C$ is a nonnegative multiple of $n$. At least one is positive.

Allow fractional use of the circuits, with one length constraint for each tape. Define
\begin{equation}\label{LP}
 H_n(\bx;A)=
     \max\left\{\sum_C\beta_C r_C:
             \beta_C\ge0,\quad \sum_C\beta_C\bv_C\le\bx\right\}.
\end{equation}
Use $H_n(\bx)$ when $A$ is understood. The feasible set is compact since $\sum_C\beta_C\le|\bx|_1/n$. A maximum occurs with at most $d$ active circuits. Indeed, if more are active their vectors are linearly dependent. Perturb the positive coefficients in the two directions of a dependence, preserving total use. Optimality forces no change in reward, and one can continue until a coefficient vanishes. The reward is at most $\min_i x_i$ since $r_C\le v_{C,i}$ for every $i$.

The value function is nondecreasing in each coordinate, homogeneous and concave. It is piecewise linear by linear programming duality, with dual
\begin{equation}\label{dual}
             H_n(\bx)=\min\{\bu\cdot\bx:
             \bu\ge0,\quad \bu\cdot\bv_C\ge r_C\ \forall C\}.
\end{equation}
The feasible vectors can be clipped at one in each coordinate, since one such coordinate alone covers the required reward for every circuit. Thus finitely many vertices of a bounded rational polytope suffice. This proves a $1$-Lipschitz bound and shows that $H_n$ is rational at rational directions. In two dimensions
\begin{equation}\label{maxshape}
                      2\max_{\bx\in\Delta} H_n(\bx)=S_n(A).
\end{equation}
For the upper bound average the circuit ratios with weights $\beta_C|\bv_C|_1$ whose sum is at most one. Equality follows by using one maximizing circuit and its normalized displacement.

\subsection{The deterministic interpretation}

Let $L_{\rm per}(\ba)$ be the optimal score in the portions of the repeated words of lengths $\ba$ starting from a fixed state. A path in the step graph realizes this score, and conversely its diagonal destinations give a common subsequence of those portions. The following bound is uniform over starting states.

\begin{prop}\label{realize}
For every integral vector $\ba\ge0$,
\[
 H_n(\ba)-dn-dn^d
       \le L_{\rm per}(\ba)\le H_n(\ba)+n^d .
\]
In particular $L_{\rm per}(\lfloor N\bx\rfloor)/N\to H_n(\bx)$.
\end{prop}
\begin{proof}
Erase closed portions of an optimal path until no state is repeated. Each erased portion is a union of circuits with additive costs and rewards. The residual path has fewer than $n^d$ steps, and the erased circuits are feasible in \eqref{LP}.

For the lower bound the claim is automatic if some coordinate is below $dn$. Otherwise put $\bb=\ba-dn\bone$. Take an optimal collection for $\bb$ with at most $d$ active circuits and round each coefficient down to an integer. This loses at most $dn^d$ rewards, because each simple circuit has at most $n^d$ steps. To reach the starting state of the next required circuit, use at most $n-1$ unit steps per coordinate. Run all copies of this circuit in succession before switching. Including the initial connector, at most $d$ connectors are needed. Fill any unused coordinates with unrewarded steps.

We use the sharper bound $H_n(\bb)\ge H_n(\ba)-dn$ in this argument. To see it, set $a_*=\min_i a_i$. The proportional reduction $(1-dn/a_*)\ba\le\bb$ and $H_n(\ba)\le a_*$ prove the bound. The limit follows by homogeneity and continuity.
\end{proof}

\begin{lem}[One changed position]\label{sensitivity}
Changing one letter in word $i$ changes $H_n(\bx)$ by at most $x_i/n$.
\end{lem}
\begin{proof}
In any long repeated word of length $\lfloor Nx_i\rfloor$, at most $Nx_i/n+1$ positions change. Delete affected matches in an optimal subsequence, use the reverse comparison, divide by $N$ and apply Proposition~\ref{realize}.
\end{proof}

In particular $H_n(\bx)$ at a fixed direction of $\Delta$ has squared sensitivities summing to at most $\sum_i x_i^2/n\le1/n$. The next section gives a bound on the whole function without covering the simplex by a net of directions.

\subsection{Mixed moments}

Let $h_{\bx}(A)$ denote the deterministic value in \eqref{LP} for allowed set $A$. For $B\subseteq I_n^d$ define
\[
    c_{\bx}(B)=\sum_{A\subseteq B}(-1)^{|B|-|A|} h_{\bx}(A).
\]
On the $d$ separate vertex classes $I_n$ connect all $d$ entries of every tuple of $B$, for example by a star. Only connected components matter, so the chosen connecting trees are immaterial. For a component $D$ write $\ba(D)$ for its vector of vertex counts by class, and define
\[
        M_{\ba}=\sum_x\prod_{i:a_i>0}(p^{(i)}_x)^{a_i}
                      \qquad (|\ba|_1>0).
\]
Then
\begin{equation}\label{mix}
                 \E H_n(\bx)=
                 \sum_{B\subseteq I_n^d} c_{\bx}(B)
                           \prod_D M_{\ba(D)}.
\end{equation}
Indeed $h_{\bx}(A)=\sum_{B\subseteq A}c_{\bx}(B)$ by cancellation. The probability that every tuple of $B$ is allowed is just the indicated product by independence of the letters at distinct positions. For a common law, each factor is $m_{|D|}$. For a common uniform law this gives a polynomial of degree at most $dn-1$ in the reciprocal alphabet size. The directional coefficients are rational for rational $\bx$. They are continuous piecewise linear functions of $\bx$ on the whole simplex.

\section{A uniform comparison of shapes}\label{sectuniform}
\sectionmark{Comparison of shapes}

Write
\[
 \cA_n=\{\ba\in\Z_{\ge0}^d:|\ba|_1=n\},\quad
 M_n=|\cA_n|=\binom{n+d-1}{d-1},\qquad K_n=n^d M_n .
\]
Define a deterministic function $B_n$ on $\Delta$ by
\begin{equation}\label{Bn}
 B_n(\bx)=\max\left\{\sum_{\ba\in\cA_n}\alpha_{\ba}
                              \frac{\ell(\ba)}n:
 \ \alpha_{\ba}\ge0,\quad\sum_{\ba\in\cA_n}\alpha_{\ba}\frac{\ba}n=\bx
                           \right\}.
\end{equation}
Automatically $\sum\alpha_{\ba}=1$. The unit directions are among the allowed vectors, so the maximum exists. The graph of $B_n$ is the upper boundary of a finite convex hull over the simplex. In particular it is continuous, also on the boundary, by its finite face description. Concavity of $G$ and $\ell(\ba)\le G(\ba)$ give $B_n\le G$.

\begin{lem}\label{envelope}
Throughout $\Delta$,
\[
             0\le G-B_n\le \frac1n+
                                \sqrt{\frac{\log M_n}{2n}} .
\]
\end{lem}
\begin{proof}
First take rational $\bx$. Take $N$ tending to infinity through multiples of $n$ and the denominators of $\bx$. In a path to $N\bx$, expand each diagonal into $d$ consecutive unit moves and cut into $k=N/n$ blocks. At most $k$ diagonal rewards meet a cut in their interior, even when a reward has length greater than $n$. There are at most $M_n^k$ sequences of block displacements. For each feasible sequence the sum of the optimal block scores has mean at most $N B_n(\bx)$ by \eqref{Bn}, using the empirical frequencies as the weights. Each letter affects this sum by at most one, with $N$ independent letters in total. Thus
\[
       \ell(N\bx)\le k+N B_n(\bx)+\sqrt{Nk\log M_n/2}.
\]
Divide by $N$ and use continuity to pass from rational directions to all directions.
\end{proof}

\subsection{From all windows to the upper comparison}

In the sampled periods take all $K_n$ windows of lengths $\ba\in\cA_n$ and all choices of starting states $\bv\in I_n^d$. Let $W_{\bv,\ba}$ be the corresponding score and set
\[
              D_n^+=\max_{\bv,\ba}
                    \big(W_{\bv,\ba}-\ell(\ba)\big)/n .
\]
The maximum is nonnegative, since some length vectors have a zero coordinate. Each window uses at most one period per word. Thus
\begin{equation}\label{Dplus}
    \E D_n^+\le\sqrt{\frac{\log K_n}{2n}},\qquad
    \PP(D_n^+>t)\le K_n e^{-2nt^2}\qquad(t>0).
\end{equation}
For a circuit $C$ of total displacement $\bv_C$, its total cost $|\bv_C|_1$ is divisible by $n$. Cut the lifted path into blocks of $n$ units, as in the proof of Lemma~\ref{envelope}. We get
\[
 r_C\le \sum_{\text{blocks }j}\ell(\ba_j)
             + |\bv_C|_1(1/n+D_n^+)
 \le G(\bv_C)+|\bv_C|_1(1/n+D_n^+).
\]
The second inequality uses superadditivity. Multiply by feasible $\beta_C$ and add. Since $\sum\beta_C|\bv_C|_1\le1$ and $G$ is nondecreasing, homogeneous and superadditive,
\begin{equation}\label{directupper}
                   H_n(\bx)\le G(\bx)+1/n+D_n^+
                             \qquad(\bx\in\Delta).
\end{equation}

\subsection{Closing a rectangle without changing its slope}

The closure in \eqref{close} alone would force each positive displacement to be an entire period. To retain the slope of a small rectangle we concatenate $n$ of its translates. For $\ba\in\cA_n$ define
\[
        J_{\ba}=\frac1n\sum_{j=0}^{n-1}W_{j\ba,\ba}
\]
with origins reduced modulo $n$. The windows are successive portions of the repeated words. They need not be independent. Their individual expectations nevertheless give $\E J_{\ba}=\ell(\ba)$.

\begin{lem}\label{repeat}
For every sample and every $\ba\in\cA_n$,
\[
                     H_n(\ba/n)\ge J_{\ba}/n .
\]
Also $D_n^-=\max_{\ba}(\ell(\ba)-J_{\ba})/n$ satisfies
\[
  \E D_n^-\le\sqrt{\frac{\log M_n}{2n}},\qquad
  \PP(D_n^->t)\le M_n e^{-2nt^2} \quad(t>0).
\]
\end{lem}
\begin{proof}
Concatenate optimal paths within the windows. Their combined displacement $n\ba$ returns the state to its origin, so the path decomposes into simple circuits. Scaling the circuit multiplicities by $1/n^2$ gives a feasible point at $\ba/n$, with reward $J_{\ba}/n$.

In tape $i$ the windows read $na_i$ consecutive positions in total, so each of its $n$ original letters is used exactly $a_i$ times. Its sensitivity for $J_{\ba}/n$ is at most $a_i/n^2$. The sum of squared sensitivities is at most
\[
                  n\sum_i (a_i/n^2)^2\le1/n.
\]
Lemma~\ref{bd} gives both estimates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainshape}]
By concavity, Lemma~\ref{repeat} and a maximizing choice of weights in \eqref{Bn},
\[
       H_n(\bx)\ge B_n(\bx)-D_n^-
                 \ge G(\bx)-1/n-\sqrt{\frac{\log M_n}{2n}}-D_n^- .
\]
Combining this with \eqref{directupper} gives
\begin{align}
 \E\|H_n-G\|_{\infty,\Delta}
     &\le \frac1n+2\sqrt{\frac{\log M_n}{2n}}+
                             \sqrt{\frac{\log K_n}{2n}},\label{uniform}\\
 \PP\left(\|H_n-G\|_{\infty,\Delta}>
       \frac1n+\sqrt{\frac{\log M_n}{2n}}+t\right)
     &\le (K_n+M_n)e^{-2nt^2} .\label{uniftail}
\end{align}
Use $M_n\le(n+1)^{d-1}$ and \eqref{mix} to finish.
\end{proof}

\subsection{Consequences for limiting directions}

The functions $\bar H_n=\E H_n$ are finite expressions in mixed moments. In the uniform norm on $\Delta$,
\[
 G=\bar H_1+\sum_{j=0}^\infty
               (\bar H_{16^{j+1}}-\bar H_{16^j})
\]
with summable norms of the differences by \eqref{uniform}. By \eqref{uniftail}, $H_n\to G$ uniformly almost surely under any coupling of the periods.

One can also locate optimal directions without a uniqueness assumption. Put $K=\arg\max_\Delta G$. Almost surely every subsequential limit of maximizing directions of $H_n$ is in $K$. Indeed if the closed set of points at distance at least $\eps$ from $K$ is nonempty, the maximum there is strictly smaller than the global one by compactness. Uniform convergence eventually excludes this set. The same reasoning applies to any fixed continuous linear penalty subtracted from both functions. For two tapes this allows a deterministic charge on the imbalance of the windings by choosing a linear functional of the two displacement coordinates.

For common laws and arbitrary $d$, the equal direction maximizes $G$ by permutation symmetry. The maximum of $dH_n$ on $\Delta$ is the greatest ratio $d r_C/|\bv_C|_1$. Consequently its expectation also gives an absolutely convergent series by differencing along the same sequence of periods. In this case the family formula \eqref{poly} works with tuples in place of pairs, the rank on $dn$ vertices obtained by joining the entries of each tuple, and the speeds just given. This follows by the argument of Lemma~\ref{presence} applied to the step circuits, with the presence of a circuit determined by its diagonal destinations.

\section{Collision information and continuity}\label{sectmoments}
\sectionmark{Collision information}

\subsection{Finite moment data}

For two tapes put
\[
              e_n^*=\frac2n+\sqrt{2\log(n^2(n+1))/n}.
\]
Proposition~\ref{partition} and \eqref{sandwich} imply that if $p,p'$ have identical collision moments through order $2n$, then
\begin{equation}\label{moment}
                         |\gamma(p)-\gamma(p')|\le 2e_n^* .
\end{equation}
This holds even when the two alphabets have different sizes. An approximate version follows from the deterministic coefficients. Write $k(\pi)$ for the number of nonsingleton blocks and $b(\pi)$ for the coefficients in \eqref{mob}. Then
\[
 |\gamma(p)-\gamma(p')|
 \le 2e_n^*+
  \left(\sum_{\pi\in\cP_n} k(\pi)|b(\pi)|\right)
             \max_{2\le i\le2n}|m_i(p)-m_i(p')|.
\]
Indeed on the unit cube changing all factors of a product by at most $\eps$ changes the product by at most the number of factors times $\eps$. For small errors in the low moments, one may choose any finite $n$ before estimating the sum. There is no assertion here of well-conditioned recovery of a probability law from its high moments.

For $d$ distinct laws the analogous conclusion uses mixed moments $M_{\ba}$ in \eqref{mix} with $a_i\le n$. For equality of these data the uniform distance between two limiting shapes on $\Delta$ is bounded by twice the right side of \eqref{uniform}, by comparison with their common mean polyhedral approximation.

\subsection{Vanishing atoms}

There is a natural limit of the formulas when positive probability moves to many new letters. Consider a sequence $p_1\ge p_2\ge\cdots\ge0$ with $\sum p_i\le1$. Use the remaining mass to sample from a nonatomic distribution disjoint from these atoms. Among countably many independent draws from the resulting law all such additional draws are distinct almost surely. Thus the only shared letters are atoms, $m_1=1$, and for $k\ge2$,
\[
                            m_k=\sum_{i\ge1}p_i^k .
\]
The proofs of Lemma~\ref{presence} and \eqref{sandwich} still apply. On this enlarged space $\gamma$ is continuous in the topology of coordinatewise convergence. In fact $p_i\le1/i$ gives uniform convergence of the moment sums for $k\ge2$. Each fixed polynomial is continuous, and the convergence to $\gamma$ is uniform.

Here is a second estimate that controls the removal of small atoms without any polynomial coefficients. For a set $B$ of letters put $s_B^2=\sum_{x\in B}p_x^2$, counting only atoms. Write $L_B(a,b)$ for the score obtained by requiring all matches to use letters of $B$. Choosing the positions of $k$ such matches gives
\begin{equation}\label{firstmoment}
 \PP(L_B(a,b)\ge k)\le\binom ak\binom bk s_B^{2k}
             \le \left(\frac{\mathrm e\,s_B\sqrt{ab}}k\right)^{2k}
                  \qquad(k\ge1).
\end{equation}
For $k\ge 2\mathrm e\,s_B\sqrt{ab}$ the last bound is at most $4^{-k}$. Summing yields
\begin{equation}\label{momcoarse}
                 \E L_B(a,b)\le 2\mathrm e\,s_B\sqrt{ab}+2 .
\end{equation}
For $a=b=n$, summing instead above $(1+\eps)\mathrm e\, n s_B$ and then letting $\eps\downarrow0$ gives
\[
          \limsup_{n\to\infty}\frac{\E L_B(n,n)}n
                              \le\mathrm e\,s_B .
\]
Thus replacing all letters in $B$ by fresh nonatomic draws decreases $\gamma$ by at most $\mathrm e\,s_B$. To see this, couple the two samples by preserving every letter outside $B$. In an optimal alignment remove the matches from $B$. Those removed matches themselves form a valid $B$-subsequence. This proves the bound, including the case $s_B=0$.

\begin{cor}\label{truncate}
For ranked atom lists $p,p'$ as above, for every $k\ge1$,
\[
 |\gamma(p)-\gamma(p')|
      \le 2\sum_{i=1}^k|p_i-p'_i|+
                     \frac{2\mathrm e}{\sqrt{k+1}}.
\]
\end{cor}
\begin{proof}
Replace atoms after $k$ on each list by a common nonatomic law with the appropriate remaining mass. Each tail has sum of squares at most $1/(k+1)$. For the truncated distributions couple independent draws position by position with disagreement probability equal to total variation distance, using the overlap of the two laws first. This distance is at most $\sum_{i=1}^k|p_i-p'_i|$ by including the remaining mass. Each disagreement costs at most one match and there are two words. Combining the three comparisons proves the estimate.
\end{proof}

A basic lower estimate is $\gamma(p)\ge\max_i p_i$, by retaining just one particular letter and applying the law of large numbers to its counts. Taking all letters in \eqref{firstmoment} gives $\gamma(p)\le\mathrm e\sqrt{m_2}$. Theorem~\ref{maindiffuse} identifies a regime in which $2$ replaces $\mathrm e$ asymptotically.

\section{The sparse complex limit}\label{sectrare}
\sectionmark{Sparse scaling}

For $t\ge1$ put one point in each row and column of a $t\times t$ torus according to a uniform permutation $\pi$ of $I_t$. Define
\[
             \rho_t=\E_\pi\, t S_t(\{(i,\pi(i)): i\in I_t\}),
             \qquad \rho_0=0 .
\]
The expectation here is simply an average over $t!$ permutations. The bound $0\le\rho_t\le t$ follows from \eqref{speed}. Define
\begin{equation}\label{entire}
                   F(c)=e^{-c}\sum_{t\ge0}\rho_t\,\frac{c^t}{t!}.
\end{equation}
This is entire. In particular $\rho_1=1,\ \rho_2=2$. The coefficient of $c^2$ in $F$ is zero, consistent with \eqref{quadratic} after rescaling.

\subsection{Circular order}

If a subset $A$ is a matching of $t$ edges on a larger $n\times n$ torus, rank the $t$ active coordinates separately in each circle and retain the resulting permutation $\pi$. Then
\begin{equation}\label{invariance}
                   n S_n(A)=t S_t(\operatorname{graph}\pi).
\end{equation}
Indeed, in a list representing a simple cycle the winding in one coordinate counts transitions to a weakly smaller representative in a linear ordering cut at a fixed origin. This follows by summing ordinary differences and adding a period exactly at those transitions. The same rule includes loops. Replacing the active coordinates by their ranks does not change any comparisons. The factor $n$ in \eqref{invariance} cancels the period in \eqref{speed}.

The same argument for general $A$ shows that $nS_n(A)$ depends only on the two circular orders of its active coordinates and their incidences. In particular one may place a matching at arbitrary distinct real coordinates in each unit circle and measure advance on the unit circle, with a return costing one. The optimal speed then equals the quantity in \eqref{invariance}.

\subsection{Partitions with a large block}

Use \eqref{fullpartition} with $z=c/n^2$. Fix $R>0$ and work on $|c|\le R$. Uniformly in $1\le k\le2n$,
\begin{equation}\label{qbound}
        |Q_k(c/n^2)|\le\exp\left(\frac R{n^2}\sum_{j<k} j\right)
                               \le e^{2R}.
\end{equation}
We first bound all terms having a block of size at least three.

\begin{lem}\label{largeblock}
Among partitions of $2n$ vertices of rank $r=2n-|\pi|$, the number having a block of size at least three is at most
\[
                     \frac{(2n^2)^r}{r!}\frac{2r^2}{n}.
\]
\end{lem}
\begin{proof}
For each partition take a canonical forest with stars from the least element of each block. It has $r$ edges, and all $r!$ orderings give different ordered lists that recover the partition. A large block forces two edges with a common vertex. Among ordered lists of $r$ arbitrary edges of the complete graph on $2n$ vertices, repetitions allowed, a specified pair shares an endpoint with probability at most $2/n$ under uniform independent sampling. Indeed for a fixed vertex the probability that an edge contains it is $1/n$. Sum over pairs of positions and use $\binom{2n}2\le2n^2$.
\end{proof}

By \eqref{rankbound}, \eqref{qbound} and Lemma~\ref{largeblock}, the contribution to $nP_n(c/n^2)$ of all partitions with a large block has modulus at most
\[
              \frac{2e^{2R}}n\sum_{r\ge1} r^3\frac{(2R)^r}{r!}
                       =O_R(n^{-1}).
\]
The rank bound matters here. Using only $S_n\le1$ would lose the factor $1/n$.

\subsection{Singletons and pairs}

The remaining partitions have $t$ cross pairs, $a$ pairs in the first vertex class and $b$ pairs in the second. Write $r=t+a+b$ and let $(n)_k$ be the falling factorial, zero if $k>n$. The number of such partitions is
\begin{equation}\label{paircount}
              \frac{(n)_{t+2a}(n)_{t+2b}}
                         {t!\,2^{a+b}a!\,b!}.
\end{equation}
Indeed choose ordered endpoints first. The cross edges are unordered as a list and the within-side pairs also have interchangeable endpoints. A uniform partition of this type has a uniform matching of the selected cross endpoints, by permutation symmetry within each vertex class. By \eqref{invariance} the average of $nS_n(A_\pi)$ at these counts is exactly $\rho_t$.

Set
\[
       B_n(t,a,b;c)=
       \frac{(n)_{t+2a}(n)_{t+2b}}{n^{2r}}\,
                         Q_{2n-r}(c/n^2)
\]
for feasible counts and set it to zero otherwise. The entire contribution of such partitions to $nP_n(c/n^2)$ is
\begin{equation}\label{partseries}
             \sum_{t,a,b\ge0}
               \frac{\rho_t c^{t+a+b}}{t!\,2^{a+b}a!\,b!}\,
                            B_n(t,a,b;c).
\end{equation}
Uniformly for $|c|\le R$ we have
\begin{equation}\label{bnapprox}
              \big|B_n(t,a,b;c)-e^{-2c}\big|
                          \le C_R (1+r)^2/n .
\end{equation}
For feasible counts the falling factorial ratio differs from one by at most
\[
             \frac{(t+2a)^2+(t+2b)^2}{2n},
\]
by bounding a product of factors in $[0,1]$ below by one minus the sum of their deficits. For $n>4R$ expand $\log(1-jc/n^2)$ at one, using the power series with constant term zero as a function of $jc/n^2$. The sum of quadratic and higher errors is $O_R(n^{-1})$. The first-order sum equals
\[
           -\frac{(2n-r)(2n-r-1)}{2n^2}c
                 = -2c+O_R((r+1)/n).
\]
The logarithms so obtained are bounded in modulus by a constant depending on $R$, so exponentiation gives the desired bound. For infeasible counts $2r>n$, which suffices directly. The finitely many small $n$ are covered by enlarging $C_R$ using \eqref{qbound}.

\begin{proof}[Proof of the complex convergence in Theorem~\ref{mainsparse}]
In \eqref{partseries} use \eqref{bnapprox} and $\rho_t\le t$. The sum with the extra factor $(1+r)^2$ is absolutely bounded on $|c|\le R$ by the exponential series and its first three derivatives. Thus replacing $B_n$ by $e^{-2c}$ costs $O_R(n^{-1})$. The sums over $a,b$ then contribute $e^{c/2}e^{c/2}=e^c$. This leaves \eqref{entire}, up to the already bounded contribution of the large blocks.
\end{proof}

The factors from within-side pairs are important. Though such pairs make no cross matches, omitting them in \eqref{paircount} would change the outer exponential in \eqref{entire}. The polynomial identity for the full equality partition allows us to keep track of precisely this effect for complex arguments.

\begin{cor}\label{coeff}
For each fixed nonnegative integer $k$,
\[
      n^{1-2k}[z^k]P_n(z)
       =\frac1{k!}\sum_{t=0}^k(-1)^{k-t}\binom kt\rho_t+O_k(1/n).
\]
\end{cor}
\begin{proof}
Apply Cauchy's integral formula on the unit circle to the difference of the two entire functions and expand \eqref{entire}.
\end{proof}

\section{Increasing subsequences on a random torus}\label{sectpoisson}
\sectionmark{The Poisson limit}

We prove a quantitative version of the second assertion of Theorem~\ref{mainsparse}. For every $\eps>0$,
\begin{equation}\label{fasy}
                F(c)=2\sqrt c+O_\eps(c^{1/6+\eps})
                                   \qquad(c\ge1).
\end{equation}
We will also give a comparison between the Poisson and finite periodic problems at positive real parameters.

\subsection{Moment estimates for a window}

Let $J_k$ be the LIS length of a uniform permutation of $k$ points, with $J_0=0$. The only external asymptotic input needed for \eqref{fasy} and Theorem~\ref{maindiffuse} is
\begin{equation}\label{bdj}
             \|J_k-2\sqrt k\|_{L^q}\le C_q k^{1/6}
                                \qquad(k\ge1)
\end{equation}
for each positive even integer $q$. This follows from the convergence of moments in \cite[Theorem 1.2]{BDJ} by increasing the constant for finitely many small indices. We do not need the value of any limiting moment.

Place $N\sim\Poi(c)$ independent uniform points on the unit square with opposite sides identified. The positions are independent of $N$, in the sense that we use the first $N$ points of an independent sequence. Almost surely no two share a row or column. Conditional on $N=t$ their relative permutation is uniform. Thus $F(c)$ is the expected optimal periodic speed for this set, by \eqref{invariance} and \eqref{entire}.

A rectangular window on the torus is the projection of a half-open rectangle of side lengths at most one. Order coordinates in the chosen lifts of the two intervals. Let $J(B)$ denote the longest chain of points of the window $B$ in the two strict coordinate orders. If $B$ is deterministic and has area $b$, its count $K$ is $\Poi(cb)$ by binomial thinning, and conditionally on $K$ the chain length has law $J_K$. Uniformly in such windows,
\begin{equation}\label{poimoment}
         \|J(B)-2\sqrt{cb}\|_{L^q}\le C'_q(1+(cb)^{1/6}).
\end{equation}
Indeed for $K\sim\Poi(\mu)$ the moment generating function of $K-\mu$ is $\exp(\mu(e^t-1-t))$. Its coefficient of $t^q$ is a polynomial in $\mu$ of degree at most $q/2$. Thus $\|K-\mu\|_q=O_q(\sqrt\mu)$ for $\mu\ge1$. Dividing by $\sqrt\mu$ bounds $\|\sqrt K-\sqrt\mu\|_q$. This last norm is bounded also for $\mu<1$ by the integer moment formula for $K$. Finally $\|K^{1/6}\|_q=O_q(1+\mu^{1/6})$ by the same bounds and monotonicity of norms. Apply \eqref{bdj} conditionally and use Minkowski's inequality.

\subsection{The effect of freely choosing origins}

Closing a longest chain of the original square gives speed equal to its length. Thus \eqref{poimoment} gives $F(c)\ge2\sqrt c-O(1+c^{1/6})$. To control the maximum over all windings, fix an integer $m\ge4$, put $\tau=1-2/m$, and use the grid of mesh $1/m$ on each circle. Let $\mathcal W_m$ consist of all positive-area windows with grid endpoints, sides of length at most one and sum of lengths at most $1+2/m$. Record the starting grid point also for a full circle. There are at most $m^4$ such windows.

For any cycle of the sampled points join successive lifts by straight increasing segments. In a full circuit the sum of coordinate advances is $u+v$, an integer. Take $m-2$ repetitions. The total length measured by the sum of advances is a multiple of $\tau$, so the resulting circular path splits exactly into intervals of length $\tau$. Choose the starting offset to avoid cutting at a sampled vertex. Points of the cycle in each interval form a chain in the rectangle swept out by its two coordinate ranges. Both side lengths are at most $\tau$. Rounding the two lower endpoints down and the two upper endpoints up to grid points increases each length by at most $2/m$. The rounded window has sides at most one, and their sum is at most $1+2/m$. This explains the reduction of block size from one to $\tau$. Without it a rounded interval could go farther than once around a circle. Almost surely no sample point lies on a grid line.

It follows that the speed of every cycle is at most
\[
                       \frac2\tau\max_{B\in\mathcal W_m}J(B).
\]
Every such window has $2\sqrt b\le 1+2/m$. By \eqref{poimoment} and the inequality $\|\max_i |Z_i|\|_q\le(\sum_i\E|Z_i|^q)^{1/q}$,
\[
 F(c)\le\frac2{1-2/m}
 \big((1+2/m)\sqrt c+C'_q m^{4/q}(1+c^{1/6})\big).
\]
Choose $m=\max(4,\lceil c^{1/3}\rceil)$ and then even $q$ with $4/(3q)\le\eps$. This proves \eqref{fasy}, completing Theorem~\ref{mainsparse}. The order in which the grid and the moment are chosen requires no bounds on the growth of $C_q$.

\subsection{A real comparison with explicit dependence on the intensity}

The following estimate works without a uniform law and does not use the complex convergence theorem. Recall $m_j=\sum_xp_x^j$ and put $c=n^2m_2$.

\begin{prop}\label{couplepoi}
For every $n\ge1$,
\[
        |nP_n[p]-F(c)|\le
           2n^2(n-1)(m_3+m_2^2)+n^2m_2^2+c^2/n .
\]
\end{prop}
\begin{proof}
Let $X_e$ be the match indicator at pair $e$, and take independent Bernoulli indicators $Y_e$ with mean $p_0=m_2$, independent of the $X$'s. The function $f(A)=nS_n(A)$ is $1$-Lipschitz under addition or deletion of an edge by Lemma~\ref{insert}. Order all pairs and replace the indicators $X_e$ by $Y_e$ in order. At one step let $A$ be the random set on the other pairs, comprising previously replaced indicators and the remaining original ones. The change in expectation up to sign is
\[
     \E\big[(X_e-p_0)\Delta_e f(A)\big],\qquad
       \Delta_e f(A)=f(A\cup\{e\})-f(A).
\]
Remove from $A$ all still original edges sharing a row or column with $e$, obtaining $A_0$. Then $\Delta_e f(A_0)$ is independent of $X_e$. Changing from $A_0$ to $A$ changes the difference by at most twice the number removed. For each neighbor $e'$ still original,
\[
             \E |X_e-p_0|X_{e'}\le m_3+p_0^2 .
\]
There are $n^2(n-1)$ unordered neighboring pairs. Summation gives the first term.

Next put independent $\Poi(p_0)$ counts in the cells. The indicators of positive counts are independent with success probability $1-e^{-p_0}$. Coupling by common uniform variables, the expected number of differences from $Y$ is at most $n^2p_0^2/2$. The expected total excess of counts above one per occupied cell is also at most $n^2p_0^2/2$.

Place the counted points independently and uniformly within their cells, giving the continuous Poisson sample of intensity $c$. This construction follows by conditioning on the total count, when the vector of cell counts is multinomial. Remove duplicate points of a cell from the continuous sample at expected cost at most $n^2p_0^2/2$ by the continuous version of Lemma~\ref{insert}, whose proof uses only forward distances. From what remains delete points until no two share a grid row or grid column, making identical deletions in the occupied-cell set. For either score the decrease lies between zero and the number deleted. Hence the absolute difference between their decreases is at most this number. The expected number of conflicting unordered pairs in the original sample is at most $c^2/n$, since two points share a grid row or column with probability at most $2/n$ and $\E\binom N2=c^2/2$. The two remaining scores agree by circular order. Combining the comparisons proves the estimate.
\end{proof}

For uniform letters with $c=n^2/\sigma$ the right side is at most $6c^2/n$. The comparison makes the approximation useful in a growing range beyond compact sets. For example, if $c\to\infty$ and $c^{3/2}=o(n)$, then $nP_n(1/\sigma)\sim 2\sqrt c$. This is still a statement about periodic means at finite period. Passing from that regime to infinite independent words requires additional estimates.

\section{Concentration at small match density}\label{sectentropy}
\sectionmark{Small match density}

From here through the proof of Theorem~\ref{maindiffuse} take two words of common law $p$ and put
\[
          s=\sqrt{m_2},\qquad \delta=m_3/s^3 .
\]
We assume $s>0$. By Cauchy--Schwarz, $m_2^2\le m_3$, while $m_3\le (\max_i p_i)m_2\le s^3$, so
\[
                             s\le\delta\le1.
\]
The total number of matches in a square of side $n$ has mean $(ns)^2$. In contrast, \eqref{momcoarse} bounds the mean length of a subsequence by a constant times $1+ns$. We want a concentration estimate on this smaller scale.

\subsection{An entropy bound for scores}

We give a proof for the particular form of the self-bounding method \cite{BLM} needed here. For a bounded strictly positive random variable $W$ put
\[
       \Ent(W)=\E[W\log W]-\E W\log \E W.
\]
For functions of independent inputs write $\Ent_i(W)$ for entropy in the $i$th variable with all the others fixed. Then
\begin{equation}\label{tensor}
                \Ent(W)\le \sum_i \E\Ent_i(W).
\end{equation}
For clarity, the decomposition of entropy into one conditional entropy and the entropy of the conditional mean follows by adding and subtracting the expectation of that mean times its logarithm. Also entropy in one variable is convex in the function, since
\[
         \Ent(W)=\E\big[W\log(W/\E W)-W+\E W\big]
\]
and $x\log(x/y)-x+y$ is jointly convex on positive pairs by the perspective of $t\log t-t+1$. Averaging over an independent input therefore does not increase the corresponding average entropy in another variable. Decompose off one input, apply induction to the remaining conditional mean, and use this convexity to get \eqref{tensor}.

\begin{lem}\label{self}
Let $Z\ge0$ be a bounded score on independent inputs. Suppose for each input $i$ there is a function $Z_i$ of the other inputs with
\[
        0\le Z-Z_i\le1,\qquad \sum_i (Z-Z_i)\le2Z.
\]
Then for $0<t<1$,
\[
     \log \E e^{t(Z-\E Z)}\le\frac{t^2\E Z}{1-t}.
\]
For $M\ge1$ scores of this kind, with individual means at most $\mu$, one has
\begin{equation}\label{selfmax}
                   \E\max_j Z^{(j)}
                      \le\mu+2\sqrt{\mu\log M}+\log M .
\end{equation}
\end{lem}
\begin{proof}
For a positive $W$, the minimum over $a>0$ of $\E[W\log(W/a)-W+a]$ is at $a=\E W$. For $W=e^{tZ}$ use $a=e^{tZ_i}$ in the conditional entropy. Writing $D_i=Z-Z_i$, and using $e^{-u}-1+u\le u^2/2$ for $u\ge0$, we get
\[
 \Ent(e^{tZ})
    \le\E\left[e^{tZ}\sum_i(e^{-tD_i}-1+tD_i)\right]
    \le t^2\E[Ze^{tZ}]
\]
because $\sum_i D_i^2\le2Z$. For $\phi(t)=\log\E e^{tZ}$ this gives
\[
                          (t-t^2)\phi'(t)\le\phi(t).
\]
Equivalently $(1-t)\phi(t)/t$ is nonincreasing, with limit $\E Z$ at zero. Rearranging proves the first bound. Taking the sum of the exponential moments gives the upper bound $\mu+(\log M)/t+\mu t/(1-t)$ for the expected maximum. Use $t=\sqrt{\log M}/(\sqrt\mu+\sqrt{\log M})$ when both quantities are positive. The other cases are immediate.
\end{proof}

For one LCS score let $Z_i$ be the score after deleting the letter at input $i$. A deletion can decrease the score only if that letter appears in every optimal alignment. Choose any one optimum as a witness. At most $2Z$ letters occur in it. The argument also applies to a sum of scores on disjoint windows partitioning the two words, using a witness in each window. Unused positions can be left out of the input list. These observations justify all uses of \eqref{selfmax} below.

\subsection{Converting side lengths to match units}

In subsequent estimates constants denoted by $C$ can increase from line to line. They are absolute. Take
\[
        r=\lceil1/s\rceil,\qquad n=br,\qquad b\in\Z,\quad b\ge4.
\]
Thus $1\le rs\le2$ and $b\le ns\le 2b$. For fixed positive integer $j$,
\begin{equation}\label{extra}
      0\le a_{n+jr}-a_n
                  \le 2\ell(jr,n+jr)
                  \le C_j\sqrt b .
\end{equation}
To prove the middle bound, remove all matches touching either of the two extra tails of length $jr$. The matches touching a given tail form a common subsequence of that tail and the entire opposite word. The last bound is \eqref{momcoarse}. In particular the cost of allowing boundedly many additional blocks of $r$ letters on either side is small on the scale $ns$.

\section{A relative error for the series}\label{sectgrid}
\sectionmark{Relative error}

A direct use of \eqref{selfmax} with the full set of partitions from Section~\ref{sectbounds} would still cost a factor involving $\log n$. When $s$ is very small this may be much larger than $\log(ns)$. We reduce the number of partitions by using the length $r$ as the unit for their endpoints.

\begin{thm}\label{coarse}
For $n=br$ as above,
\[
 \max\left\{\gamma(p)-\frac{a_n}n,\,
                 P_n[p]-\frac{a_n}n\right\}
            \le C s\sqrt{\frac{\log b}b}.
\]
Both differences in the maximum are nonnegative. Consequently the same bound applies to $|P_n[p]-\gamma(p)|$.
\end{thm}

\begin{proof}
First consider the periodic windows in \eqref{windowmax}. Whenever each length is at most $n-2r$, round the two starting coordinates down and the two ending coordinates up to multiples of $r$. Each window is still at most one period long. The total length of the two enlarged windows is at most $n+4r$. There are at most $b^2(b+1)^2$ rounded pairs, and their mean scores are at most $a_{n+4r}/2$ by transposition and monotonicity. By \eqref{momcoarse} and \eqref{extra} this is at most $Cb$.

If one original length exceeds $n-2r$, its companion has length less than $2r$. For the longer window, a single fixed period splits any cyclic interval into at most two ordered pieces. Round the short window outwards to a grid window of length at most $4r\le n$. The original score is bounded by twice the score of one fixed full period against that short enlarged window, by splitting the subsequence at the wrap on the long side. The number of such comparisons including the choice of side is at most $2b(b+1)$, and each has mean $O(\sqrt b)$ by \eqref{momcoarse}. The words remain independent.

Apply \eqref{selfmax} to each group of windows. The maximum over both groups is bounded by the sum of their separate nonnegative maxima, with the factor of two for the short-window comparisons. This gives
\[
                 \E W\le a_n/2+C\sqrt{b\log b}.
\]
Together with \eqref{upperstep} it proves the estimate for $P_n[p]$.

For fresh words take $N$ a multiple of $n$ and write $k=2N/n$. Choose an optimal alignment, split each diagonal and cut into blocks of $n$ units. At each cut round both coordinates \emph{down} to multiples of $r$, keeping the initial and terminal points. The resulting sequence is nondecreasing in each coordinate and still partitions the words. In each coordinate the rounded displacement differs from the old one by less than $r$. The new displacements have sum at most $n+2r$ per block. Their two entries in grid units have at most $(b+2)^2$ possibilities.

An intact match of an original block that fails to belong to its new rectangle must use a position beyond a rounded \emph{end}, since starts moved to the left. In either tape all these lost positions are contained in a union of at most $k$ grid intervals of $r$ letters. Let $V_X$ be the largest score obtained from any such selection of intervals in the first tape against the entire second tape. The selected intervals are read in their original order. Define $V_Y$ symmetrically. The lost matches touching each selection are a subsequence of the selected positions against the other tape. It follows pointwise that
\begin{equation}\label{gridbound}
         L(N,N)\le k+\max_\pi B_\pi+V_X+V_Y ,
\end{equation}
where $B_\pi$ is the sum for a fixed rounded partition and the maximum ranges over at most $(b+2)^{2k}$ feasible partitions. The term $k$ covers split rewards. Allowing an overlap between the two lists of lost matches only enlarges the bound.

The mean of each $B_\pi$ is at most $ka_{n+2r}/2\le Ckb$ by \eqref{swap} and monotonicity. Lemma~\ref{self} gives
\[
            \E\max_\pi B_\pi\le k a_n/2+C k\sqrt{b\log b}.
\]
For $V_X$, the number of possible selections satisfies
\[
             \sum_{j=0}^k\binom{N/r}j
                     \le \left(\frac{\mathrm e N}{rk}\right)^k
                     =(\mathrm e b/2)^k.
\]
Indeed put $x=kr/N\le1$ in $(1+x)^{N/r}$ and bound $x^j$ below by $x^k$ for $j\le k$. Each selection has mean score at most
\[
             2\mathrm e\,s\sqrt{krN}+2\le C k\sqrt b
\]
by \eqref{momcoarse}. Another use of \eqref{selfmax} bounds each of $\E V_X,\E V_Y$ by $Ck\sqrt{b\log b}$. Divide \eqref{gridbound} in expectation by $N$ and let $N$ tend to infinity. Since $k/N=2/n$ and $ns\ge b$, this completes the proof.
\end{proof}

For example one may start the series at the period $4r$ and use $b=4\cdot16^J$. The error divided by $s$ then decays at least as fast as a constant times $\sqrt{J+1}\,4^{-J}$, uniformly even as the letter law varies with $J$. The proof of Theorem~\ref{main} instead gives small explicit constants for the absolute error at periods independent of the law.

\section{Large alphabets and diffuse letter laws}\label{sectdiffuse}
\sectionmark{Diffuse laws}

The leading term for uniform letters was proved in \cite{KLM}. We use the random bipartite match graph of that paper, but we need a comparison sensitive to $m_3$, including the case where some letters are much more frequent than most. We will deduce Theorem~\ref{maindiffuse} from the one-sided estimates
\begin{equation}\label{onesided}
      2-C\delta^{2/5}\le\gamma(p)/s
             \le 2+C(\delta\log(2/\delta))^{1/4}.
\end{equation}

\subsection{Random order inside a graph}

Generate the two words of length $n$ with their vertices initially labeled but unordered. Form the graph of equalities and only then apply independent uniform orders on the two sides. The resulting words have exactly the original joint law, by exchangeability. Conditional on the unordered data, any fixed matching of $k$ edges has longest increasing submatching distributed as $J_k$ of Section~\ref{sectpoisson}. Indeed its two relative endpoint orders are independent uniform permutations. This remains true for each member of a decomposition into matchings chosen before the orderings. No independence is needed between the resulting chain lengths.

Set $h=ns$ and let $K$ be the total number of edges. Counting pairs of edges gives
\begin{equation}\label{countvar}
              \E K=h^2,\qquad
              \Var K\le h^2+2n^3 m_3
                       = h^2+2h^3\delta .
\end{equation}
Disjoint edges have independent indicators. A neighboring pair is present with probability $m_3$ and there are $n^2(n-1)$ unordered neighboring pairs. The same count shows that deleting every edge incident to a vertex of degree at least two leaves a matching of size $K_0$ with
\begin{equation}\label{discard}
                    \E(K-K_0)\le2h^3\delta .
\end{equation}

\begin{lem}\label{lowdiff}
If $h\ge1$ and $h\delta\le1$, then
\[
        \frac{a_n}h\ge 2-C(h^{-2/3}+h\delta).
\]
\end{lem}
\begin{proof}
The matching used in \eqref{discard} gives a lower bound on the score. The moment estimate \eqref{bdj} and Jensen's inequality yield
\[
        a_n\ge 2\E\sqrt{K_0}- C\E K_0^{1/6}
                  \ge 2\E\sqrt{K_0}- C h^{1/3}.
\]
Since $|\sqrt x-h|\le |x-h^2|/h$ for $x\ge0$, we get
\[
 \E\sqrt{K_0}\ge h-\frac{\sqrt{\Var K}+\E(K-K_0)}h
            \ge h-\sqrt{1+2h\delta}-2h^2\delta.
\]
Dividing by $h$ and using the hypotheses gives the claim.
\end{proof}

\subsection{Coloring the remaining edges for the upper estimate}

An upper bound based on charging one full match for each discarded edge in \eqref{discard} needlessly pays for many incompatible pairs. Instead split the symbols into the two groups
\[
                B=\{x:p_x>1/n\},\qquad B^c=\{x:p_x\le1/n\}.
\]
The contribution of the first group to any optimal subsequence is at most $L_B(n,n)$. As $\sum_{x\in B}p_x^2\le n m_3$, \eqref{momcoarse} gives
\begin{equation}\label{heavy}
                \E L_B(n,n)\le 2\mathrm e\, h\sqrt{h\delta}+2.
\end{equation}

Consider the unordered graph of matches from $B^c$ only. Give its edges positive integer colors in any fixed order, using the least color absent from edges already colored at the two endpoints. Each color class is a matching. Write $N_j$ for the size of class $j$ and $D_e$ for the number of other edges sharing an endpoint with edge $e$. The greedy rule gives the deterministic estimate
\begin{equation}\label{color}
             \sum_{j\ge2}(j-1)^2N_j\le\sum_e D_e^2 .
\end{equation}
Conditional on a specified edge being formed by two copies of a given letter $x\in B^c$, $D_e$ has the binomial distribution with parameters $2(n-1)$ and $p_x$. Its second moment is bounded by
\[
                    2np_x+(2np_x)^2\le 6np_x .
\]
There are $n^2$ possible edges and the probability of two specified copies is $p_x^2$. Consequently
\begin{equation}\label{colorenergy}
                \E\sum_{j\ge2}(j-1)^2N_j
                          \le6n^3m_3=6h^3\delta .
\end{equation}
The split at $1/n$ is what allows this estimate to use only the third moment.

\begin{lem}\label{updiff}
For $h=ns\ge1$,
\[
                \frac{a_n}h\le 2+C(h^{-2/3}+\sqrt{h\delta}).
\]
\end{lem}
\begin{proof}
Within a single common subsequence the edges of any one color form an increasing submatching. Bound their number separately for each color. For the first color \eqref{bdj} and $\E N_1\le h^2$ give the expectation bound
\[
                   2\E\sqrt{N_1}+C\E N_1^{1/6}
                                \le 2h+C h^{1/3}.
\]
For the remaining colors use $\E J_k\le C\sqrt k$, including $k=0$. The total expected contribution is at most
\[
 C\sum_{j\ge2}\sqrt{\E N_j}
 \le C\left(\sum_{j\ge2}\frac1{(j-1)^2}\right)^{1/2}
       \left(\E\sum_{j\ge2}(j-1)^2N_j\right)^{1/2}
 \le C h\sqrt{h\delta}.
\]
Add \eqref{heavy} and divide by $h$.
\end{proof}

\subsection{Choice of scale}

\begin{proof}[Proof of \eqref{onesided} and Theorem~\ref{maindiffuse}]
It suffices to take $\delta$ sufficiently small. For the lower estimate choose $n=\lceil\delta^{-3/5}/s\rceil$. Then $h\asymp\delta^{-3/5}$ and $h\delta\le1$. Superadditivity and Lemma~\ref{lowdiff} bound $\gamma(p)/s$ from below by $2-C\delta^{2/5}$.

For the upper estimate take $r=\lceil1/s\rceil$ and
\[
             b=\left\lceil\sqrt{\frac{\log(2/\delta)}{\delta}}\right\rceil,
             \qquad n=br.
\]
Since $b\le h\le2b$, Theorem~\ref{coarse} and Lemma~\ref{updiff} imply
\[
 \frac{\gamma(p)}s
       \le 2+C\left(b^{-2/3}+\sqrt{b\delta}
                         +\sqrt{\frac{\log b}{b}}\right).
\]
Both square roots are $O((\delta\log(2/\delta))^{1/4})$, and the first error term is smaller. On a uniform alphabet $s=\delta=\sigma^{-1/2}$, yielding the stated estimate. In particular the one-sided lower error for $\gamma_\sigma$ is $O(\sigma^{-7/10})$.
\end{proof}

\subsection{A criterion and a limiting example}

The condition $\delta\to0$ is equivalent to requiring that no single letter carry a positive fraction of the collision probability in the limit. Indeed, with $p_*=\max_x p_x$,
\[
                 (p_*/s)^3\le \delta\le p_*/s .
\]
Thus Theorem~\ref{maindiffuse} applies, for example, to laws on $k$ symbols satisfying $p_*\le A/k$ for fixed $A$ as $k\to\infty$, since $s\ge k^{-1/2}$. It also applies without any bound on the support size in terms of $s$.

A small collision probability by itself does not force the constant $2$. For integer $k\ge2$ take one atom of mass $1/k$ and spread the rest uniformly over $k^4$ further symbols. Then $s\sim1/k$ and $\delta\to1$. Retaining the large atom alone gives $\gamma\ge1/k$. Conversely the other symbols have collision mass at most $k^{-4}$, so the removal estimate in Section~\ref{sectmoments} gives $\gamma\le 1/k+\mathrm e/k^2$. Thus the ratio tends to one in this example.

\section{What the series determines}\label{scope}
\sectionmark{Scope}

The series \eqref{series} specifies the value for each alphabet by a single family of polynomials and a uniform tail estimate. There is a useful distinction between its two finite interpretations. For a sampled torus the scalar score $S_n$ optimizes the direction as well as the path. A fixed direction instead requires the resource constraints of \eqref{LP}. Taking a maximum before expectation can alter the answer at finite period, while \eqref{uniform} shows why both choices agree in the balanced limit for a common law.

For a strict example let $n=2$ and take a uniform binary law. With positive probability the first word has two different letters and the second repeats one of them. All matches then occupy a single row. In the balanced direction $(1/2,1/2)$, at most every other position of the first word can be used. A single loop attains this bound, so $2H_2(1/2,1/2)=1/2$. Example~\ref{twoedge} gives $S_2=2/3$. Since the mean function $\bar H_2$ is symmetric and concave, it is maximized at the balanced direction. Thus
\[
             2\max_{\bx\in\Delta}\E H_2(\bx)
                      < 2\E\max_{\bx\in\Delta} H_2(\bx).
\]

The estimates also clarify the roles of the two sparse limits. At fixed $c$ the entire function in \eqref{entire} retains the effects of choosing circular origins and multiple windings among finitely many points. At growing $c$ the moment comparison with increasing subsequences controls the gain from these choices. For infinite independent words the comparison must also control how blocks are selected. Rounding their endpoints and accounting separately for the omitted positions in \eqref{gridbound} makes that cost small relative to the collision scale.

The formula leaves open whether any $\gamma_\sigma$ for $\sigma\ge2$ has a simpler expression in familiar constants, and it gives no arithmetic classification of these numbers. In particular, rationality of every partial sum does not imply rationality of its limit.

\section*{Methodology}
OpenAI Codex, using GPT-6, developed the mathematical arguments under human direction, searched the literature and prepared the manuscript. The initial series argument received a separate AI review. A further AI review checked the sparse scaling and diffuse law arguments in Sections~8--12. The proofs use no numerical evidence. No independent human review or formal verification is claimed.


\clearpage
\begin{thebibliography}{99}
\markboth{References}{}
\renewcommand{\baselinestretch}{1}\small
\setlength{\itemsep}{2pt}

\bibitem{Alexander}
K.~S. Alexander,
The rate of convergence of the mean length of the longest common subsequence,
\emph{Ann. Appl. Probab.} \textbf{4} (1994), 1074--1082.
\href{https://mathematicaster.org/teaching/lcs22/alexander_lcs.pdf}{Article}.

\bibitem{BDJ}
J. Baik, P. Deift and K. Johansson,
On the distribution of the length of the longest increasing subsequence of random permutations,
\emph{J. Amer. Math. Soc.} \textbf{12} (1999), 1119--1178.
\arx{math/9810105}.

\bibitem{BLM}
S. Boucheron, G. Lugosi and P. Massart,
On concentration of self-bounding functions,
\emph{Electron. J. Probab.} \textbf{14} (2009), 1884--1899.
\doi{10.1214/EJP.v14-690}.

\bibitem{BC}
B. Bukh and C. Cox,
Periodic words, common subsequences and frogs,
\emph{Ann. Appl. Probab.} \textbf{32} (2022), 1295--1332.
\arx{1912.03510}.

\bibitem{Bund}
R. Bundschuh,
High precision simulations of the longest common subsequence problem,
\emph{Eur. Phys. J. B} \textbf{22} (2001), 533--541.
\doi{10.1007/s100510170102}.

\bibitem{CS}
V. Chv\'atal and D. Sankoff,
Longest common subsequences of two random sequences,
\emph{J. Appl. Probab.} \textbf{12} (1975), 306--315.
\doi{10.2307/3212444}.

\bibitem{Dancik}
V. Dan\v{c}\'ik,
Common subsequences and supersequences and their expected length,
\emph{Combin. Probab. Comput.} \textbf{7} (1998), 365--373.
\doi{10.1017/S096354839800368X}.

\bibitem{Frazier}
Z. Frazier,
Certified lower bounds above 0.8 for the Chv\'atal--Sankoff constant via a symmetric dynamic-programming automaton,
\href{https://hexagonmath.org/2612.00653v1}{Hexagon 2612.00653v1} (2026).

\bibitem{GZT}
N. Gaevoy, B. Zolotov and A. Tiskin,
Doubly-periodic string comparison,
in \emph{36th Annual Symposium on Combinatorial Pattern Matching},
LIPIcs \textbf{331} (2025), Article 13.
\doi{10.4230/LIPIcs.CPM.2025.13}.

\bibitem{GHI}
R. Gong, C. Houdr\'e and \"U. I\c{s}lak,
A central limit theorem for the optimal alignments score in multiple random words,
\arx{1512.05699} (2015).

\bibitem{HMS}
G.~T. Heineman, C. Miller, D. Reichman, A. Salls, G. S\'ark\"ozy and D. Soiffer,
Improved lower bounds on the expected length of longest common subsequences,
\arx{2407.10925} (2024).

\bibitem{HM}
C. Houdr\'e and H. Matzinger,
Closeness to the diagonal for longest common subsequences in random words,
\emph{Electron. Commun. Probab.} \textbf{21} (2016), Article 36.
\doi{10.1214/16-ECP4029}.

\bibitem{Karp}
R.~M. Karp,
A characterization of the minimum cycle mean in a digraph,
\emph{Discrete Math.} \textbf{23} (1978), 309--311.
\doi{10.1016/0012-365X(78)90011-0}.

\bibitem{KLM}
M. Kiwi, M. Loebl and J. Matou\v{s}ek,
Expected length of the longest common subsequence for large alphabets,
\emph{Adv. Math.} \textbf{197} (2005), 480--498.
\doi{10.1016/j.aim.2004.10.012}.

\bibitem{KS}
M. Kiwi and J. Soto,
On a speculated relation between Chv\'atal--Sankoff constants of several sequences,
\arx{0810.1066} (2008).
\doi{10.1017/S0963548309009900}.

\bibitem{LMT}
J. Lember, H. Matzinger and F. Torres,
The rate of the convergence of the mean score in random sequence comparison,
\arx{1011.2688} (2010).

\bibitem{LMV}
J. Lember, H. Matzinger and A. Vollmer,
Optimal alignments of longest common subsequences and their path properties,
\arx{1407.1233} (2014).
\doi{10.3150/13-BEJ522}.

\bibitem{LRW}
R. Li, W. Ren and Y. Wen,
Expected length of the longest common subsequence of multiple strings,
\arx{2504.10425} (2025).

\bibitem{LH}
Q. Liu and C. Houdr\'e,
Simulations, computations, and statistics for longest common subsequences,
\arx{1705.06826} (2017).

\bibitem{Lueker}
G.~S. Lueker,
Improved bounds on the average length of longest common subsequences,
\emph{J. ACM} \textbf{56} (2009), no.~3.
\doi{10.1145/1516512.1516519}.

\bibitem{McD}
C. McDiarmid,
On the method of bounded differences,
in \emph{Surveys in Combinatorics, 1989}, edited by J. Siemons,
Cambridge University Press, 1989.
\doi{10.1017/CBO9781107359949.008}.

\bibitem{NG}
D. Niedbala Giraudin,
Upper bounds for the Chv\'atal--Sankoff constants $\gamma_k$, $k\ge3$.
Lueker's canonicity machine beyond the binary alphabet,
\href{https://hexagonmath.org/2610.00709v1}{Hexagon 2610.00709v1} (2026).

\bibitem{Atlas}
ProofAtlas,
\href{https://www.proofatlas.ai/open-problems/\#problem-exact-value-of-the-chvatal-sankoff-constant-for-the-longest-common-subsequence-of-random-strings}{Exact value of the Chv\'atal--Sankoff constant for the longest common subsequence of random strings},
Top 500 open math problems, rank 424, January 1, 2027. Problem statement.

\bibitem{Sokal}
A.~D. Sokal,
The multivariate Tutte polynomial (alias Potts model) for graphs and matroids,
\arx{math/0503607} (2005).

\bibitem{Tiskin}
A. Tiskin,
The Chv\'atal--Sankoff problem: understanding random string comparison through stochastic processes,
\arx{2212.01582} (2022).

\bibitem{Tomar}
T.~S. Tomar,
Certified upper bounds for the Chv\'atal--Sankoff constant,
\href{https://hexagonmath.org/2611.00467v1}{Hexagon 2611.00467v1} (2026).
\end{thebibliography}
\end{document}